\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,tabularx}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage{enumitem,fancyhdr}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=teal!65!black,urlcolor=blue!50!black]{hyperref}
\hypersetup{pdfauthor={David Ganz},pdftitle={Equal Border Ranks, Different Schemes: Nonreduced Symmetric Sections of Tensor Secant Varieties},pdfdisplaydoctitle=true}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\DeclareMathOperator{\Pf}{Pf}

\DeclareMathOperator{\rank}{rank}

\setlist{itemsep=2pt,topsep=5pt}
\allowdisplaybreaks[2]

\title{\vspace{-1.7em}Equal Border Ranks, Different Schemes:\\[2pt]
\large Nonreduced Symmetric Sections of Tensor Secant Varieties}
\author{David Ganz}
\date{December 2026}
\begin{document}
\maketitle\vspace{-1.2em}
\begin{abstract}
We restrict the equations of the ordinary fifth secant variety of the Segre product to triples of symmetric $4\times4$ matrices over $\mathbb C$. We prove that the resulting ideal is the product of the intrinsic fifth and fourth secant ideals for the Segre--Veronese embedding of bidegree $(1,2)$. The same formula holds for the ordinary border cactus ideal. The nilradical is square-zero and is the coordinate ring of the fourth secant shifted by six degrees.

In arbitrary characteristic, equations at threshold $a+h$ in format $3\times n\times n$ vanish to order at least $2h+1$ along the ordinary $a$th secant for $a\ge n$ and $h\ge1$. The bound is sharp when $2(a+h)+1\le3n$. For $5\le q\le\lfloor(3n-2)/2\rfloor$ the symmetric linear intersections at threshold $q$ are nonreduced along the intrinsic $(q-1)$st secant. We also construct affine-linear families on which both exact ranks and all four border ranks agree everywhere, while the ordinary and intrinsic ideals induce $J^{2h+1}$ and $J^{h+1}$ for an arbitrary polynomial ideal $J$ and any prescribed finite sequence of successive thresholds.
\end{abstract}
\tableofcontents

\section{Introduction}

A triple of symmetric matrices has two natural border ranks. In an ordinary decomposition the two matrix factors may vary independently. In a partially symmetric decomposition they coincide in every summand. At a fixed threshold one can compare the two ranks by intersecting an ordinary secant variety with the linear space of symmetric triples. Even when the two tests accept exactly the same tensors, their equations can impose different conditions on infinitesimal families.

\subsection{The fifth secant}

Let $W_n$ be the space of symmetric triples in the space of all triples of $n\times n$ matrices. We use affine cones. Write $B_q$ for the ordinary border-rank-at-most-$q$ cone and $S_q$ for the intrinsic partially symmetric cone in $W_n$. Write $C_q$ and $Z_q$ for their respective border cactus analogues. All four cones are reduced. If $I$ is an ideal in the larger coordinate ring, $I|_{W_n}$ denotes its image in the coordinate ring of $W_n$.

For complex triples, Cartwright, Erman and Oeding~\cite[Theorem~1.1 and Remark~5.5]{CEO} identify the intrinsic prime ideals through threshold five and deduce equality of the two border rank tests in that range. For $n=4$ their equations give a particularly simple pair of ideals. On $W_4$ put
\[
 M=\begin{pmatrix}0&A&B\\-A&0&C\\-B&-C&0\end{pmatrix},
 \qquad p=\Pf(M).
\]
The intrinsic fifth ideal is $(p)$, and the intrinsic fourth ideal is generated by the order-ten principal Pfaffians of $M$. The question is which multiples of $p$ can be obtained by restricting equations that hold for all ordinary tensors of border rank at most five.

\begin{center}
\fbox{\begin{minipage}{.91\linewidth}
\textbf{Main result (Theorem~\ref{thm:exact}).}
For $n=4$ over $\mathbb C$,
\[
 I(B_5)|_{W_4}=I(C_5)|_{W_4}=I(S_5)I(S_4)=p\,I(S_4).
\]
The nilradical in either intersection has square zero and is isomorphic as a graded module to $\mathbb C[S_4](-6)$. Its support is exactly $S_4$.
\end{minipage}}
\end{center}

The degree-six equation $p$ detects the reduced hypersurface. Its class in the intersection ring survives precisely along the smaller secant. For example, the first nonzero equations in the restricted ideal have degree eleven. To see the product in one direction, take cofactors of the ordinary exterior matrix and then impose symmetry. For the converse, at a general point of $S_4$ the Pfaffian has order two, while every ordinary fifth equation has order at least three. Thus after division by $p$ one still has an equation of the fourth secant.

\subsection{Orders and nilpotents}

The order comparison extends well beyond this example. Suppose the ground field is algebraically closed, of arbitrary characteristic. For $n\ge2$, $a\ge n$ and $h\ge1$, every equation of $B_{a+h}$ has order at least $2h+1$ along $B_a$ (Theorem~\ref{thm:order}). The elementary estimate from adding $h$ simple tensors would give $h+1$. The improvement comes from projecting the simple tensors modulo the first-order motions of $n$ summands. There is no quadratic equation on this projection. Taking coefficients in sums of projected tensors makes that fact effective for every $h$, including in small characteristic.

On symmetric triples, the analogous Pfaffians can have order $h+1$. Their squares are ordinary determinantal equations. This distinction produces nilpotents in the full linear intersection. For
\[
 5\le q\le\left\lfloor\frac{3n-2}{2}\right\rfloor
\]
the support of the nilradical contains $S_{q-1}$, for both $B_q\cap W_n$ and $C_q\cap W_n$ (Theorem~\ref{thm:support}). We give lower bounds on the numbers of local generators and exhibit linear sections on which the missing equations can be seen explicitly.

\subsection{Families with identical rank functions}

To study several thresholds at once, let $J$ be any ideal of a polynomial ring over a field $K$, and fix $l\ge1$. We construct a single affine-linear embedding $\Phi$ into symmetric triples of some side $m$ for which, for all $0\le h<l$,
\begin{align*}
 \Phi^* I(B_{m+h})=\Phi^* I(C_{m+h})&=J^{2h+1},\\
 \Phi^* I(S_{m+h})=\Phi^* I(Z_{m+h})&=J^{h+1}.
\end{align*}
Here and below ideals are extended when the field is extended. All six ranks, including both exact ranks, equal $m$ on the zero set and $m+l$ everywhere else, even in characteristic two (Theorem~\ref{thm:powers}). More generally we realize determinantal ideals of matrices of path polynomials.

The power comparison on a family and the assertion about the full linear intersection require different arguments. A multiple point on a line can arise from tangency to a reduced variety. To prove nonreducedness of the ambient intersection we exhibit functions whose squares vanish there and whose classes survive restriction to our test families.

\subsection{Related work}

\paragraph{Restriction and symmetry.}
The study of rank under a linear restriction includes the rank-preserving and border-rank-preserving pairs of Buczy\'nski, Ginensky and Landsberg~\cite{BGL}. Here the linear space is $W_n$ and we compare ideals before taking a radical. Comon, Golub, Lim and Mourrain~\cite{CGLM} studied symmetric tensor rank. Shitov~\cite{Shitov} gave a counterexample to the equality of ordinary and symmetric exact ranks. Gesmundo, Oneto and Ventura~\cite{GOV} consider partial symmetries and simultaneous decompositions. For work on the fully symmetric minimal border rank problem, see Ma\'ndziuk and Ventura~\cite{MV}. Our nilpotents are compatible with equality of the two border ranks at every point of a family.

\paragraph{Exterior equations.}
Strassen's commutation method~\cite{Strassen} leads to the exterior matrix used here. Ottaviani~\cite{Ottaviani} relates the partially symmetric version to defective secant varieties and plane curves. Cartwright, Erman and Oeding~\cite[Example~5.4]{CEO} discuss the classical fifth hypersurface in side four, crediting Toeplitz. We use their intrinsic ideal theorem as an input. Related approaches to secant equations include Landsberg and Manivel~\cite{LM}, Landsberg and Ottaviani~\cite{LO} and Draisma and Kuttler~\cite{DK}. For connections between matrix commutation and rank, see \cite{Friedland,LandsbergMichalek,Koiran,JLP}.

\paragraph{Finite schemes and multiplicity.}
For background on border apolarity and finite spanning schemes see \cite{BBHilbert,BBCactus,Buczynski}. We give a direct argument for length-bounded spans, so the lower equations used below do not require any smoothability assumption. The other scheme structure at issue is the inverse image of a reduced cone. These two uses of schemes are independent. The embedded component in our fifth intersection already appears for the ordinary border rank cone.

\paragraph{Path polynomials and degenerations.}
We use the path model of algebraic branching programs~\cite{Nisan}. The same use of a unitriangular inverse to record paths occurs in the three-slice section of \cite{GanzThree}. Earlier universality results concern unit tensor orbit closures~\cite{GanzUnit}, five slices with prescribed circuit inputs~\cite{GanzFive} and cubic border rank~\cite{GanzCubic}. The latter also treats powers of a prescribed ideal. Our simultaneous comparison has two different exponents at the same threshold in one affine space. We prove the constructions independently here. The key rank-saving degeneration comes from approximate matrix multiplication~\cite{BCLR,LR}, and the conversion of generic rank strata to ideal equalities uses the determinantal prime ideal theorem~\cite{BV}.

\section{Four cones and their exterior equations}\label{sec:exterior}

\subsection{Fields, cones and restrictions}

Fix a field $K$ and an algebraic closure $k$. Our geometric statements are over $k$ unless otherwise indicated. In
\[
 V_n=k^3\otimes k^n\otimes k^n,\qquad
 W_n=\{(A,B,C)\in V_n:A=A^{\mathsf T},\ B=B^{\mathsf T},\ C=C^{\mathsf T}\},
\]
we identify tensors with ordered triples of matrices. In characteristic two the fixed subspace $W_n$ is used directly, without passing to the quotient by interchanging the two factors. A tensor is concise if the three maps given by contraction against one factor have full ranks $3,n,n$, respectively.

The ordinary simple tensors have form $a\otimes u\otimes v$. The partially symmetric ones have form $a\otimes u\otimes u$. Their projectivizations are the Segre variety $X$ and the Segre--Veronese variety $Y$ of bidegree $(1,2)$. The inclusion $Y\to X$ is induced by the diagonal map on the last two factors and is a closed immersion in every characteristic. The four cones at a positive integer $q$ are as follows.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Reduced closure of the union of cones over spans & On $X$ & On $Y$\\
\midrule
At most $q$ points & $B_q$ & $S_q$\\
Finite schemes of length at most $q$ & $C_q$ & $Z_q$\\
\bottomrule
\end{tabular}
\end{center}
For a finite scheme the projective linear span is defined by the linear forms restricting to zero on the scheme. We allow arbitrary finite schemes, including nonreduced ones. The length of a scheme on $Y$ and its span are preserved on $X$. Consequently
\[
 S_q\subseteq B_q\subseteq C_q,\qquad
 S_q\subseteq Z_q\subseteq C_q.
\]
The four geometric ranks are the respective least thresholds for membership. Exact ranks count actual summands over the field of the point. All closures are Zariski closures.

For an affine family $T$ over $K$ and a cone $D$ over $k$, write $T^*I(D)$ for the ideal generated by substitutions into $I(D)$, with no radical taken. Equations over $K$ mean the contraction of the geometric ideal to the ambient coordinate ring over $K$. In the families below the lower inclusions are given by equations over $K$. Upper inclusions descend because $R/J\to (R/J)\otimes_K k$ is injective for a $K$-algebra $R$ and any ideal $J$. This convention permits identities of formal polynomials also over finite fields. A later substitution preserves an ideal equality by extension of ideals, without any flatness hypothesis on that substitution.

\subsection{The exterior matrix}

\begin{lemma}[Exterior equations]\label{lem:exterior}
For an ordinary triple let
\[
 M(A,B,C)=\begin{pmatrix}
 0&A&B\\-A&0&C\\-B&-C&0
 \end{pmatrix}.
\]
On $C_q$, and hence on $B_q$, its rank is at most $2q$. This bound also holds after selecting the same sets of rows and columns in each slice. Each matrix-factor flattening has rank at most $q$.

For symmetric slices $M$ is alternating. Its order-$(2q+2)$ principal Pfaffians vanish on $Z_q$ and $S_q$, and their squares belong to $I(C_q)|_{W_n}$ and $I(B_q)|_{W_n}$. One can equally take corresponding principal subsets in all slices first.

Over any commutative coefficient ring where $A$ of size $m$ is invertible, elimination splits off an invertible block of size $2m$ and leaves
\begin{equation}\label{eq:schur}
 C A^{-1}B-B A^{-1}C .
\end{equation}
For symmetric triples the elimination is by a congruence of determinant one. Thus at $q=m+h$ with $h\ge0$ the order-$(2q+1)$ minor ideal is the order-$(2h+1)$ minor ideal of \eqref{eq:schur}. In the symmetric case the order-$(2q+2)$ principal Pfaffian ideal is the order-$(2h+2)$ principal Pfaffian ideal of \eqref{eq:schur}.
\end{lemma}

\begin{proof}
Let a tensor lie in the affine cone over the span of a finite scheme in $X$ with coordinate algebra $D$ of dimension $d\le q$. The three coordinate line bundles trivialize on this scheme since $D$ is a product of Artinian local rings, and each rank-one projective module over a local ring is free. Use the induced trivialization of their tensor product. The three first-factor coordinates restrict to $a,b,c\in D$ and the matrix-factor coordinates give lists $u_i,v_j\in D$. A tensor in the span annihilates the kernel of the restriction of ambient linear forms, so it defines a linear functional on the restriction image. Extend this to $\eta\colon D\to k$. Its entries are
\[
 A_{ij}=\eta(u_i a v_j),\quad B_{ij}=\eta(u_i b v_j),\quad
 C_{ij}=\eta(u_i c v_j).
\]
This factors each matrix-factor flattening through $D$. It also factors $M$ through the map on $D^3$ given by the alternating matrix with upper entries $a,b,c$. The input maps in the three blocks have columns $v_j$, and the output maps have rows $z\mapsto\eta(u_i z)$. Restricting the lists preserves the factorization.

On every local factor of $D$ at least one of $a,b,c$ is a unit, as the projective coordinates generate the unit ideal. Move it to the first off-diagonal position and clear the other two entries by a change of basis. This gives an invertible alternating block of size two and a zero block of size one. The rank over $k$ is therefore $2d$ for this middle map, bounding the composite. Taking closures gives the stated ordinary rank bounds. On symmetric triples the square of a principal Pfaffian is the corresponding determinant, which gives both its square membership and the vanishing on the reduced intrinsic cones.

The inverse of the leading block of $M$ has off-diagonal blocks $-A^{-1},A^{-1}$ in that order. The Schur complement is \eqref{eq:schur}. The triangular eliminations are transposes of each other in the alternating case. Under invertible row and column operations the ideals of minors are unchanged by Cauchy--Binet and application of the inverse. The same invariance for principal Pfaffians under congruence follows by expanding their alternating multilinear expression in the selected vectors. Each transformed Pfaffian is a sum of original ones times minors of the basis change. These identities hold integrally by the signed matching formula, also in characteristic two.

On the block diagonal matrix, including the whole leading block recovers every indicated complementary minor or Pfaffian times a unit. Any nonzero term from using fewer leading indices involves a larger complementary minor or Pfaffian, which belongs to the required ideal by expansion. This proves the assertions, with impossible sizes interpreted as giving zero ideals.
\end{proof}

To conclude that a Pfaffian gives a nonzero nilpotent, we must show that the Pfaffian itself does not belong to the restricted ordinary ideal. We begin with an order test for precisely this purpose.

\section{Sharp orders of vanishing along lower secants}\label{sec:order}

We work over an algebraically closed field $k$ of arbitrary characteristic.
The order of $F$ at $T$ is the least degree of a nonzero homogeneous
component in $F(T+Z)$ as a polynomial in $Z$, and is infinite for the
zero polynomial. Thus order at least $d$ means membership in the $d$th
power of the maximal ideal of $T$. The condition is closed in the point
$T$, since every coefficient of the expansion is polynomial in $T$.

\begin{theorem}[Vanishing in the ordinary tensor space]\label{thm:order}
In format $3\times n\times n$, let $n\ge2$, $a\ge n$, $h\ge1$ and
$q=a+h$. Every equation of $B_q$, hence every equation of $C_q$,
has order at least $2h+1$ at every point of $B_a$.
If $2q+1\le3n$, a single $(2q+1)$-minor of $M$ attains this order
at a general point of $S_a$, and also at a general point of $B_a$.
\end{theorem}

The argument uses the relation between low-degree equations and
sums of points that underlies the prolongation method
\cite[\S4]{SidmanSullivant}. The key feature of three slices is that
after quotienting by the variations of $n$ general summands the
projected simple tensors satisfy no quadratic equation. We include
the coefficient argument to cover small characteristic.

\begin{lemma}\label{lem:projected-sums}
Let $D$ be a cone in a finite-dimensional vector space $E$, containing
zero, spanning $E$, and satisfying no nonzero homogeneous quadratic
equation. A polynomial of degree at most $2h$ that vanishes on all
sums of $h$ members of $D$ is zero.
\end{lemma}

\begin{proof}
For $h=1$ separate the homogeneous components by scaling and use the
hypotheses. Suppose $h\ge2$ and let $G$ be such a polynomial.
For any fixed $w\in D$, expand
\[
 G(z+tw)=\sum_{j=0}^{2h} t^j G_j(z,w).
\]
Each coefficient vanishes when $z$ is a sum of $h-1$ members
of $D$. For $j\ge2$ its degree in $z$ is at most $2(h-1)$.
Induction gives $G_j(z,w)=0$ for all $z\in E$ and $w\in D$.

Choose a basis in $D$. Taking $w$ to be a basis vector and its
coordinate in $z$ to be zero shows that $G$ has degree at most one in
each coordinate separately. For fixed $z$, the coefficient
$G_2(z,w)$ is a homogeneous quadratic in $w$ and so vanishes on all
of $E$. For distinct $i,j$ the coefficient of $w_iw_j$ in $G_2$
is the sum of the monomials of $G(z)$ containing $z_i z_j$, with
these two variables removed and the coefficients unchanged. This
forces every monomial of degree at least two to vanish. The constant
and linear terms vanish by the spanning hypothesis. This argument
uses no division by factorials.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:order}]
First set $a=n$. By a change of bases in the two matrix factors, a
general sum of $n$ simple tensors has the form
\[
 T=\sum_{i=1}^n a_i\otimes e_i\otimes e_i ,
\]
where the three-vectors $a_i$ are nonzero, pairwise projectively
distinct, and every three are independent. These are nonempty open
conditions on the summand parameters, as are independence of the
two lists of matrix-factor vectors. It therefore suffices by density
to work at these $T$ for arbitrary equations of $B_{n+h}$.

Let $L$ be the image of the differential of the sum parametrization
at this presentation. View a displacement $Z$ as a matrix of
three-vectors $Z_{ij}$. On the diagonal the entries of $L$ are
unrestricted, and at $(i,j)$ with $i\ne j$ they fill
$\langle a_i,a_j\rangle$ independently. Indeed varying $a_i$
gives the diagonal variation. Varying the third factor of summand
$i$ in direction $e_j$ and the second factor of summand $j$ in
direction $e_i$ gives the two off-diagonal directions at $(i,j)$.
Varying all factors linearly in a parameter gives, for every
$l\in L$, a curve $T+tl+O(t^2)$ of sums of $n$ simple tensors.
Here and below $O(t^2)$ means divisibility by $t^2$.

The quotient by $L$ has independent coordinates
\[
 z_{ij}=\det(a_i,a_j,Z_{ij})\qquad(i\ne j).
\]
The cone $D$ of projected simple tensors is given parametrically by
\[
 z_{ij}=u_i v_j\,\ell_{ij}(c),\qquad
 \ell_{ij}(c)=\det(a_i,a_j,c).
\]
It contains every coordinate axis by choosing $u,v$ supported in
one coordinate each. To test a quadratic equation, group its monomials
by the multisets of their row indices and column indices. These groups
have distinct monomials in $u,v$. Each group consists of a single
monomial or the two matchings of two distinct rows with two distinct
columns. For both matchings to be available the row set must be
disjoint from the column set, since diagonal entries are excluded.
In that case the two products of linear forms in $c$ are
nonproportional. Indeed distinct unordered pairs give
nonproportional forms by independence of any three $a_i$, and
factorization in the polynomial ring is unique. Thus no nonzero
quadratic vanishes on $D$.

Let $G$ be the first nonzero homogeneous term of an equation of
$B_{n+h}$ expanded at $T$. Add $t$ times any sum of $h$ simple tensors
to the curve realizing $l$. Taking the coefficient of $t^{\deg G}$
shows that $G$ vanishes on $L$ plus all these sums. In a linear
splitting of the quotient, the $L$ coordinate of each such lift can
be varied arbitrarily. Hence every coefficient of $G$ in the $L$
variables vanishes on sums of $h$ projected simple tensors.
Lemma~\ref{lem:projected-sums} excludes $\deg G\le2h$.

For general $a\ge n$ translate an equation of $B_{a+h}$ by a fixed
sum of $a-n$ simple tensors. The result vanishes on $B_{n+h}$ by
closure. Applying the bound just proved and varying the translating
sum gives order at least $2h+1$ on a dense subset of $B_a$.
Closedness gives the claim everywhere.

For sharpness write $s=a-n$ and assume $2q+1\le3n$, so
$n-2s\ge2h+1$. Choose distinct $\lambda_i\in k$ and use
\begin{equation}\label{eq:paired-base}
 A=I_n,\qquad B=\operatorname{diag}(\lambda_1,\ldots,\lambda_n),
 \qquad C_0=\sum_{j=1}^s
 (e_{2j-1}+e_{2j})(e_{2j-1}+e_{2j})^{\mathsf T}.
\end{equation}
The first two slices together cost $n$ partially symmetric terms, and
the third adds $s$. In the Schur complement $C_0B-BC_0$ the first
$2s$ positions give $s$ invertible alternating pairs, with zero
elsewhere. Thus the exterior matrix has rank $2a$. Choose $2h+1$
unused positions and let $R$ be the cyclic permutation matrix on
these positions, extended by zero. Replace $C_0$ by $C_0+tR$ in
the ordinary space. On the selected positions $RB-BR$ is an
invertible weighted permutation matrix. The minor using the first
$2n$ indices of $M$, then the $2s$ paired positions and the $2h+1$
selected positions in the last block, is a nonzero constant times
$t^{2h+1}$ by elimination. This minor vanishes on $C_q$ by
Lemma~\ref{lem:exterior}. Its order at \eqref{eq:paired-base} is
therefore exactly $2h+1$. Nonvanishing of a coefficient of this
degree is open on the irreducible cones $S_a$ and $B_a$.
\end{proof}

\section{Local generators and the support of the nilradical}\label{sec:local-support}

For this section let $X$ be either scheme-theoretic intersection
$B_q\cap W_n$ or $C_q\cap W_n$, and write $\mathcal N$ for its
nilradical sheaf. At a closed point $T$ write $\mathfrak m_T$ for
the maximal ideal of $\mathcal O_{X,T}$. The dimension of
$\mathcal N_T/\mathfrak m_T\mathcal N_T$ counts the minimum number
of local module generators.

\begin{theorem}\label{thm:support}
Let $m\le n$, $m\le a<q$ and $2q+2\le3m$. At every closed point
$T\in S_a$ in matrix side $n$ one has
\[
 \dim_k\bigl(\mathcal N_T/\mathfrak m_T\mathcal N_T\bigr)
 \ \ge\ \binom{3m-2a}{2(q-a)+2}.
\]
The same bound holds at the corresponding projective points.
In particular, if $5\le q\le\lfloor(3n-2)/2\rfloor$, the support
of $\mathcal N$ contains the whole of $S_{q-1}$.
\end{theorem}

\begin{proof}
First work in side $m$. Set $h=q-a$, $s=a-m$ and use the point
\eqref{eq:paired-base} with $m$ replacing $n$. There are
$m-2s=3m-2a$ unused indices. For each subset $J$ of $2h+2$ unused
indices take the principal Pfaffian $p_J$ of $M$ on its first $2m$
indices and the $2s$ paired indices together with $J$ in its last
block. Its square belongs to the restricted ordinary ideal by
Lemma~\ref{lem:exterior}, since the determinant has size $2q+2$.
Vary $C_0$ by a symmetric matrix $Z$ with zero diagonal on the
unused positions, zero elsewhere. Congruence elimination gives
\[
 p_J(I_m,B,C_0+Z)
 =c_J\,\Pf\bigl(((\lambda_j-\lambda_i)Z_{ij})_{i,j\in J}\bigr),
 \qquad c_J\in k^\times .
\]
The factors from the leading block and the paired positions are
units. These polynomials are independent of one another and
homogeneous of degree $h+1$. Indeed each matching monomial has
nonzero coefficient and its vertex set recovers $J$.

This independence of the degree-$(h+1)$ terms in the full symmetric
displacements is an open condition on the center of expansion. It
therefore holds at a general point of $S_a$ in side $m$. We claim
that the classes of the $p_J$ are independent modulo the maximal
ideal times the nilradical at such points. Theorem~\ref{thm:order}
gives order at least $2h+1$ for the restricted ordinary ideal.
Moreover a lift of any local nilpotent vanishes on $S_q$ locally,
because the reduced $S_q$ is contained in $X$. After clearing a
denominator that is a unit, its numerator vanishes on all of $S_q$
by irreducibility. Every such numerator has order at least $h+1$
at every point of $S_a$. Indeed, adding a sum of $h$ partially
symmetric simple tensors to a point of $S_a$ gives a point of
$S_q$. Choose a basis of the symmetric tensor space from partially
symmetric simple tensors, which span in all characteristics by
expanding $(u+v)^{\otimes 2}$. Each homogeneous term through
degree $h$ vanishes on every subspace spanned by at most $h$ of
these basis vectors, hence is zero by inspection of monomials.
A denominator that is a unit preserves order. Thus a lift of a
member of the maximal ideal times the nilradical has order at
least $h+2$, since $2h+1\ge h+2$. This proves the independence.

For side $n\ge m$, first extend the point by zero and take the
same Pfaffians on the chosen coordinates. Their squares still
vanish in the local intersection ring by Lemma~\ref{lem:exterior}.
Restriction from the larger intersection to the smaller one is
defined since zero extension preserves the upper bounds on
both ranks. For the cactus cone use the closed embedding of the
smaller Segre variety, preserving the spans and lengths of finite
schemes. This local restriction carries the maximal ideal times the
nilradical into its counterpart in the smaller ring, and therefore
preserves the lower bound by the independent classes just obtained.

For clarity, passing from side $m$ to general points in side $n$
requires attention when $a>m$, since a general list of $a$ vectors
need not fit into an $m$-dimensional subspace.
Apply the preceding proof with $m'=\min(a,n)$ in place of $m$.
This can only increase the binomial coefficient. If $m'=n$, we
already have the bound on a dense open subset of $S_a$. If $m'=a<n$,
every sum of $a$ partially symmetric simple tensors is supported on a
matrix subspace of dimension at most $a$, which can be carried into
the chosen subspace by congruence. The congruence translates of the
dense set from side $a$ are therefore dense in $S_a$ in side $n$.
Formally the action map from the product of the general linear group
and the smaller $S_a$ has dense image, and the product with its
dense open subset still has dense image. Congruences preserve $X$
and its nilradical.

The locus of points where the displayed lower bound holds is closed
by a local finite presentation of $\mathcal N$, since it is given by
an upper bound on the rank of a presentation matrix in the residue
field. This proves the result everywhere on $S_a$. On a chart
where a specified linear coordinate is nonzero the affine cone is
a product of the projective chart with the multiplicative group.
Adjoining a Laurent variable extends the nilradical, as the Laurent
polynomial ring over a reduced ring is reduced. The generator counts
in the fibers thus agree with their projective counterparts.
For the last assertion take $a=q-1$ and $m=\min(n,q-1)$. The two
inequalities $2q+2\le3n$ and $2q+2\le3(q-1)$ follow from the stated
range.
\end{proof}

\section{The fifth secant in matrix side four}\label{sec:exact}

We now work over $\mathbb C$. Put $R=\mathbb C[W_4]$,
$P=I(S_4)$ and $p=\Pf(M|_{W_4})$. The degree of $p$ is six.
We use the intrinsic equations of Cartwright, Erman and
Oeding~\cite[Theorem~1.1 and Example~5.4]{CEO}. For the cones
$S_j$ with $j\le5$ their theorem gives a prime ideal generated
by the $(j+1)$-minors of the horizontal matrix of the three
slices and the principal Pfaffians of $M$ of size $2j+2$.
Permuting the first-factor coordinates and changing signs converts
their matrix to the one used here. In side four the horizontal
minors for $j=4,5$ exceed the matrix size, so
\begin{equation}\label{eq:ceo-four}
 I(S_5)=(p),\qquad
 P=(\,\Pf(M_{\widehat i\,\widehat j}) : 1\le i<j\le12\,)
 \quad\text{on }W_4,
\end{equation}
where the hats delete both rows and columns with the indicated indices.
Lemma~\ref{lem:exterior} also gives $Z_j=S_j$ for $j=4,5$, since the
displayed Pfaffians vanish on the corresponding length-$j$ spans
and their closures, and the intrinsic cones are reduced.

\begin{theorem}[The full restricted ideals]\label{thm:exact}
In $R$ one has the identity of homogeneous ideals
\[
 I(B_5)|_{W_4}=I(C_5)|_{W_4}=(p)P=I(S_5)I(S_4).
\]
The common intersection has reduction $S_5$ and square-zero nilradical
isomorphic as a graded $R$-module to $(R/P)(-6)$. The support of
the nilradical is exactly $S_4$. On projectivization the nilradical
is the twist by $-6$ of the structure sheaf of $\mathbb P(S_4)$,
pushed forward to the intersection.
\end{theorem}

\begin{proof}
Every $F\in I(B_5)|_{W_4}$ vanishes on $S_5$, so $F=pG$ by
\eqref{eq:ceo-four}. Theorem~\ref{thm:order} gives order at least
three for $F$ along $S_4$. On the other hand $p$ has order exactly
two at a general point of $S_4$. The order is at least two by the
partially symmetric sum argument in Theorem~\ref{thm:support}.
For equality take $m=a=4$, $h=1$ in that proof. The single
Pfaffian indexed by the four unused positions is $p$ itself,
and its quadratic term is nonzero. Since lowest nonzero homogeneous
terms multiply in a polynomial ring, $G$ vanishes on a dense
subset of $S_4$ and hence belongs to $P$. This proves the inclusion
in $(p)P$.

Conversely every order-eleven minor of the ordinary exterior matrix
vanishes on $C_5$ by Lemma~\ref{lem:exterior}. On symmetric triples
the off-diagonal cofactors of $M$ are
$\pm p\,\Pf(M_{\widehat i\,\widehat j})$. To verify this first use a
generic alternating matrix $D$ of size twelve and differentiate
$\det D=\Pf(D)^2$ with respect to an independent upper triangular
entry $D_{ij}$. The two opposite cofactors have opposite signs by
transposition in size eleven, so the determinant derivative is twice
the $(i,j)$ cofactor. The matching expansion of $\Pf(D)$ gives
derivative $\pm\Pf(D_{\widehat i\,\widehat j})$. Cancel two and
specialize to the symmetric exterior matrix. Thus every generator
of $(p)P$ lies in $I(C_5)|_{W_4}$. The inclusion
$I(C_5)\subseteq I(B_5)$ completes the ideal comparison.

Since $p\in P$, the ideal $(p)/(p)P$ has square zero and quotient
ring $R/(p)$ reduced. It is therefore the nilradical. Multiplication
by $p$ identifies it with $(R/P)(-6)$ by cancellation in the domain
$R$. This also gives the support and the projective statement.
\end{proof}

\begin{corollary}[Primary decomposition and nonsplitting]\label{cor:primary}
Let $\mathfrak m_T\subset R$ be the ideal of a point of $W_4$ and put
\[
 Q=\bigcap_{T\in S_4}\mathfrak m_T^3 .
\]
The equality $(p)P=(p)\cap Q$ is an irredundant primary
decomposition, with $Q$ primary to $P$. At every point of $S_4$ the
surjection from the local intersection ring to the local ring of
its reduction has no section as a $\mathbb C$-algebra map. The same
nonsplitting holds projectively along $\mathbb P(S_4)$.
\end{corollary}

\begin{proof}
One has $P^3\subseteq Q\subseteq P$. If $UV\in Q$ and $U\notin P$,
then $V$ has order at least three on the dense open subset of $S_4$
where $U$ is nonzero. The condition on order is closed, so $V\in Q$.
This proves primariness. The product $(p)P$ lies in $Q$ since $p$
has order at least two throughout $S_4$. Conversely $pG\in Q$
forces $G\in P$ using the general order two of $p$ as in
Theorem~\ref{thm:exact}. The decomposition is irredundant since
$p\notin Q$ and $Q$ contains the cube of a nonzero degree-five
generator of $P$, which does not belong to the prime ideal $(p)$.

In the local intersection ring at a point of $S_4$, the class of
$p$ is nonzero with square zero and annihilator $P$ localized there.
Every partial derivative of $p$ belongs to $P$ by the order bound.
A section would have to lift the images of polynomial coordinates
$x_i$ of $W_4$ to $x_i+p g_i$ for some local elements $g_i$. But
\[
 p(x+p g)=p(x)+p(x)\sum_i g_i\,\partial_i p(x)=p(x)\ne0
\]
in that ring, contradicting the relation on the reduction. The same
calculation uses the dehomogenized polynomial on each projective
coordinate chart. Its class is nonzero there by the sheaf statement
in Theorem~\ref{thm:exact}, and its first derivatives still vanish
along the dehomogenized fourth secant. The argument applies also at
nonclosed points by localization.
\end{proof}

\section{Determinantal ideals and rank decompositions}\label{sec:tools}

The proofs that follow use three facts. A rank condition on a pair of independent matrices has a radical ideal that is easy to specialize. A two-pivot degeneration gives the required border rank bound on that independent family. Finally, a bilinear-form argument allows symmetric decompositions even in characteristic two.

\subsection{Independent matrices before specialization}

For any matrix $F$ write $I_j(F)$ for its ideal of order-$j$ minors, with $I_0(F)=(1)$ and impossible orders giving the zero ideal. We will repeatedly use
\begin{equation}\label{eq:DE}
 D_h(F)=I_{h+1}(F),\qquad
 E_h(F)=\sum_{\substack{i+j=2h+1\\i,j\ge0}}I_i(F)I_j(F)
       =I_{2h+1}(F\oplus F^{\mathsf T}).
\end{equation}
In the last identity, each nonzero block diagonal minor is a signed product, and all such products occur. The two ideals have the same radical since the rank of the block sum is twice that of $F$. For polynomial entries this follows over $k$ by the Nullstellensatz and over $K$ by contraction.

\begin{lemma}[Two flags of determinantal ideals]\label{lem:flags}
Let $X,Y$ be two matrices of independent indeterminates over $k$ with disjoint variable sets. They may have different shapes. For an integer $u\ge0$, the vanishing ideal of $\rank X+\rank Y\le u$ is
\[
 \bigcap_{\substack{a+b=u\\ a,b\ge0}}
 \big(I_{a+1}(X)+I_{b+1}(Y)\big)
 =
 \sum_{\substack{i+j=u+1\\i,j\ge0}} I_i(X)I_j(Y).
\]
In particular a polynomial vanishing on this rank locus belongs to the displayed sum before any further polynomial substitution.
\end{lemma}

\begin{proof}
The classical generic determinantal ideal theorem~\cite[Theorem~2.10 and Remark~2.12]{BV} gives the prime ideal $I_{a+1}(X)$ for the locus of rank at most $a$, with the zero ideal for a vacuous bound. The vanishing ideal of the product of two such loci is the sum of their ideals in the joint ring. Indeed the tensor product of their coordinate rings embeds into the functions on pairs of points. Write a finite tensor using linearly independent functions in the first factor and evaluate at each point of the second. This proves injectivity. The rank-sum locus is the finite union of these products, proving the intersection formula.

Choose vector-space bases of $k[X]$ and $k[Y]$ adapted to the finite descending flags of their minor ideals. Each basis vector has a level, the largest index of an ideal containing it. All spaces in the asserted identity are spanned by subsets of the product basis. A basis product of levels $s,t$ is in every sum in the intersection if and only if there are no $a\ge s$, $b\ge t$ with $a+b=u$. This says $s+t\ge u+1$. Equivalently there are $i\le s$, $j\le t$ with $i+j=u+1$, exactly the condition for membership in the right hand side.
\end{proof}

The step of making $Y$ the transpose of $X$ can turn this radical ideal into a nonradical one. The use of independent variables in the lemma permits us to carry divisibility through that step.

\subsection{Two pivots in five summands}

Write $\alpha x u$ for $\alpha\otimes x\otimes u$, and use primes to name independent vectors. The following degeneration is the missing-entry matrix multiplication construction of Bini, Capovani, Romani and Lotti~\cite{BCLR}, in coordinates suited to our blocks. See also Landsberg and Ryder~\cite[\S6]{LR}.

\begin{lemma}\label{lem:pivots}
Two blocks of the same orientation,
\[
 \alpha(xu+x'u')+\beta(yv+y'v')+\gamma(xv+x'v'),
\]
have geometric border rank at most five in every characteristic. The same holds for their simultaneous transposes.
\end{lemma}

\begin{proof}
Consider the following sum of five simple tensors:
\begin{align*}
 &\alpha(x+x')(v+t u')
   -(\alpha-t\gamma)x\big(v+t(u'-u)\big)\\
 &\quad+\beta(x'+ty)(v+v')
   +(\beta-t\gamma)\big(-x'+t(y'-y)\big)v'
   -(\alpha+\beta)x'v .
\end{align*}
The constant term vanishes. The linear coefficient from the first line is $\alpha(xu+x'u')+\gamma xv$ and that from the second is $\beta(yv+y'v')+\gamma x'v'$. Divide the sum by $t$ and evaluate the resulting polynomial tensor at zero. This is a specialization from rank at most five over the punctured line. The calculation uses polynomial identities with integral coefficients. Transposition interchanges the last two factors.
\end{proof}

\subsection{Bilinear forms}

\begin{lemma}\label{lem:orthogonal}
A nondegenerate symmetric bilinear form on a nonzero finite-dimensional space over a field admits an orthogonal basis if it is nonalternating. The zero space has the empty orthogonal basis.
\end{lemma}
\begin{proof}
Split off lines of nonzero norm until the remainder is alternating. Outside characteristic two a symmetric alternating form is zero, so the remaining nondegenerate space is zero. In characteristic two a nonzero alternating remainder splits into hyperbolic pairs by choosing vectors with nonzero pairing and passing to the orthogonal complement. Retain one split line with basis vector $l$ of norm $a\ne0$. Rescale a hyperbolic pair $u,v$ to have pairing $a$. The three vectors
\[
 l+u,\qquad l+v,\qquad l+u+v
\]
are mutually orthogonal of norm $a$ and therefore independent. This replaces the line and pair by three orthogonal lines. Repeat with one of these lines and each remaining pair.
\end{proof}

If $T$ is an invertible basis matrix and $H$ is a Gram matrix, then
$T(T^{\mathsf T}HT)^{-1}T^{\mathsf T}=H^{-1}$. For an orthogonal basis this expresses $H^{-1}$ as a sum of basis squares divided by their norms. Over an algebraically closed field the vectors can also be rescaled to norm one.

\section{Linear families and local nilpotents in arbitrary characteristic}
\label{sec:small}

We now construct a linear family on which the two kinds of equations
can be compared at every threshold. The family uses a rectangular
matrix of parameters and only the sum of its two dimensions as the
minimum matrix side. This makes it possible to study small formats and
to count local generators along different rank strata. We work over
an algebraically closed field $k$ of arbitrary characteristic.

\subsection{Two determinantal ideals on one family}

Fix $a,b\ge 1$, $e\ge 0$ and $m=a+b+e\le n$. For matrices
$X$ of size $b\times a$ and $Y$ of size $a\times b$, let
$\Theta(X,Y)$ have slices
\begin{equation}\label{eq:small-param}
 A=I_m,\qquad
 B=\begin{pmatrix}I_a&Y&0\\X&0&0\\0&0&0\end{pmatrix},
 \qquad C=\operatorname{diag}(0_a,I_b,0_e).
\end{equation}
The displayed matrices are extended by zeros to side $n$. Set
$\theta(X)=\Theta(X,X^{\mathsf T})$. This is an affine-linear
embedding into $W_n$. For nonnegative $h$, put
\[
 D_h=I_{h+1}(X),\qquad
 E_h=\sum_{\substack{i,j\ge 0\\i+j=2h+1}} I_i(X) I_j(X)
     =I_{2h+1}(X\oplus X^{\mathsf T}).
\]
The last equality follows by expanding the minors of a block diagonal
matrix. We write $k[X]$ for the polynomial ring in the entries of $X$.

\begin{theorem}[Linear sections at successive thresholds]\label{thm:small}
For every $h\ge0$, with $q=m+h$, one has
\begin{align*}
 \theta^*I(B_q)=\theta^*I(C_q)&=E_h,\\
 \theta^*I(S_q)=\theta^*I(Z_q)&=D_h.
\end{align*}
All four geometric border ranks on $\theta(X)$ equal $m+\rank X$.
For $1\le h<\min(a,b)$ the nilradical of $k[X]/E_h$ is the
square-zero module $D_h/E_h$, and its annihilator as a $k[X]$-module
is exactly $I_h(X)$.
\end{theorem}

\begin{proof}
First apply Lemma~\ref{lem:exterior} on the selected $m$ coordinates.
The exterior matrix splits by elimination into an invertible block of
size $2m$ and
\begin{equation}\label{eq:small-schur}
 CB-BC=\begin{pmatrix}0&-Y&0\\ X&0&0\\0&0&0\end{pmatrix}.
\end{equation}
Thus the ordinary minors of order $2q+1$ give every product of a
minor of $X$ and a minor of $Y$ whose orders sum to $2h+1$, up to
sign. At $Y=X^{\mathsf T}$ they give $E_h$. For the partially
symmetric cones, take principal Pfaffians of order $2q+2$ using the
whole leading block and $h+1$ indices in each of the first two
groups of the last block. Elimination on each selected submatrix is a
congruence of determinant one. The leading Pfaffian is a constant unit
and the remaining Pfaffian equals the corresponding $(h+1)$-minor of
$X$ up to sign. This gives $D_h$. These arguments put the stated
determinantal ideals inside the respective pullbacks. When an order
exceeds the possible size, the corresponding inclusion is vacuous.

\paragraph{Independent arrows.}
For the reverse ordinary inclusion, keep $X$ and $Y$ independent.
Regard them as maps $X\colon U\to V$ and $Y\colon V\to U$, where
$U=k^a$ and $V=k^b$. We show that on the product of the rank
strata $\rank X=i$, $\rank Y=j$ the ordinary border rank is at most
\begin{equation}\label{eq:small-rank}
 m+\left\lceil (i+j)/2\right\rceil .
\end{equation}
By irreducibility of each rank stratum, which also follows from the
parametrization by full-rank factorizations, it suffices to do this
on a nonempty open subset.

Take $i\ge j$. Generically $YX$ has $j$ distinct nonzero eigenvalues
and rank $j$. Indeed its characteristic polynomial has a factor
$t^{a-j}$ since its rank is at most $j$. The remaining factor must
have nonzero constant term and nonvanishing discriminant. These
conditions hold for rectangular diagonal examples with $j$ distinct
nonzero products, and are vacuous for $j=0$. In particular the zero
eigenspace has dimension $a-j$. For eigenvectors $u_s$ with nonzero
eigenvalues $\lambda_s$, the vectors $Xu_s$ satisfy
$Y(Xu_s)=\lambda_s u_s$. Thus
\[
 U=\bigoplus_{s=1}^j k u_s\ \oplus\ker(YX),\qquad
 V=\bigoplus_{s=1}^j k Xu_s\ \oplus\ker Y .
\]
On the remaining two summands the map $Y$ is zero and $X$ has rank
$i-j$, so it can be put into unit pivots by changes of bases. All these
basis changes are block conjugations preserving $A,C$ on the selected
coordinates. For $i<j$ take $XY$ on $V$ instead and interchange the two
arrows.

Each paired eigenline block has two diagonal coefficient vectors
$\alpha=(1,1,0)$ and $\beta=(1,0,1)$, and off-diagonal coefficient
$\gamma=(0,1,0)$. Any two off-diagonal entries $s,t$ of its
$\gamma$-matrix can be completed to a rank-one matrix by taking the
diagonal entries $1,st$. Absorb the two diagonal corrections into
$\alpha,\beta$. Thus each such block uses at most three simple terms.
A lone unit pivot also costs three terms on its two coordinates. Two
unit pivots of the same orientation have border rank at most five on
four coordinates by Lemma~\ref{lem:pivots}, transposing if necessary.
The three coefficient vectors are independent in every characteristic.
Each unused coordinate costs one term. Taking the sum of the block
decompositions, with a common degeneration parameter for the paired
pivots, gives the bound
\[
 m+\min(i,j)+\left\lceil |i-j|/2\right\rceil
   =m+\left\lceil(i+j)/2\right\rceil .
\]
Zero extension preserves this upper bound, which proves
\eqref{eq:small-rank} by closedness.

It follows that every equation of $B_q$ evaluated on $\Theta(X,Y)$
vanishes when $\rank X+\rank Y\le 2h$. By Lemma~\ref{lem:flags} this
puts the evaluation in $\sum_{i+j=2h+1}I_i(X)I_j(Y)$.
Only now do we substitute $Y=X^{\mathsf T}$, obtaining membership
in $E_h$ with all multiplicities retained. The upper inclusion for
$C_q$ follows from $B_q\subseteq C_q$.

\paragraph{Transpose arrows.}
Put $d=\min(h,a,b)$. For a general matrix $X$ of rank $d$, the
symmetric endomorphism $X^{\mathsf T}X$ has $d$ distinct nonzero
eigenvalues and rank $d$. This is again an open condition, attained
on a rectangular diagonal matrix with distinct nonzero squares. Its
nonzero eigenlines are mutually orthogonal and orthogonal to its
kernel for the standard dot product. Since they and the kernel give
a direct sum decomposition, each of these subspaces is nondegenerate.
In particular the eigenlines are nonisotropic. Their images under
$X$ are nonisotropic and mutually orthogonal by
$\langle Xu,Xv\rangle=\langle u,X^{\mathsf T}Xv\rangle$.
The two remaining spaces are $\ker X$ and $\ker X^{\mathsf T}$.
These spaces are nondegenerate and, whenever of positive dimension,
generically nonalternating. The latter condition is open by local
frames on the rank stratum and holds on the diagonal example.

By Lemma~\ref{lem:orthogonal}, these complements have orthogonal
bases, also in characteristic two. Scale the basis vectors on both
spaces to norm one using algebraic closedness. In the resulting
orthonormal bases the two arrows are rectangular diagonal and
transpose to one another. The operations are congruences preserving
$A,C$. On each active two-dimensional block the common off-diagonal
entry $s$ is realized by $s(u+v)(u+v)^{\mathsf T}$ in the second
slice, for the two coordinate vectors $u,v$. Subtract the diagonal
corrections from the two diagonal terms. This gives three partially
symmetric summands on each active block and one per unused coordinate.
Thus $\theta(X)$ lies in $S_{m+d}$ on this dense open set. By
closedness and primeness of the generic minor ideal
\cite{BV}, every equation of $S_q$ restricts to a member of $D_h$,
including when $D_h=0$. The same holds for $Z_q$.

For a point of rank $\rho$ in the parameter space, the upper bound
just proved at $h=\rho$ is $m+\rho$ for all four geometric ranks.
The exterior matrix has rank $2m+2\rho$ there by
\eqref{eq:small-schur}, giving the matching lower bound.

\paragraph{The annihilator on the parameter space.}
Since $\rank(X\oplus X^{\mathsf T})=2\rank X$, one has
$\sqrt{E_h}=D_h$ by determinantal primeness. Assume
$1\le h<\min(a,b)$. The inclusions
\[
 D_h^2\subseteq I_h(X)D_h\subseteq E_h
\]
give square-zero multiplication and one inclusion for the annihilator.
If $fD_h\subseteq E_h$, evaluate at any matrix $X_0$ of rank $h-1$.
At this point a minor of order $s$ vanishes to order at least
$\max(0,s-h+1)$ by column expansion about $X_0$. Every element
of $E_h$ therefore vanishes to order at least three. Some element of
$D_h$ has order exactly two. Indeed by constant row and column
operations put $X_0$ into the form with $h-1$ initial unit pivots
and zeros elsewhere, and extend the pivot minor by two rows and
columns. Its lowest term is a two by two determinant in the new
coordinates. The transformed minor belongs to $D_h$ by multilinearity.
It follows that $f(X_0)=0$. The rank-$(h-1)$ stratum is dense in
the variety defined by $I_h(X)$, which is prime, so $f\in I_h(X)$.
\end{proof}

\subsection{Local generators along the rank strata}

The nilpotents on the parameter space lift to the full symmetric
linear intersection. This lifting matters because a linear section
of a reduced variety can itself be nonreduced.

\begin{corollary}\label{cor:small-generators}
Let $1\le h<\min(a,b)$ and let $X_0$ have rank $t<h$.
For either $B_{m+h}\cap W_n$ or $C_{m+h}\cap W_n$, write
$\mathfrak m$ and $\mathcal N$ for the maximal ideal and the
nilradical of its local ring at $\theta(X_0)$. Then
\[
 \dim_k \mathcal N/\mathfrak m\mathcal N
 \ \ge\ \binom{a-t}{h+1-t}\binom{b-t}{h+1-t}.
\]
The indicated number of independent classes can be represented by
elements of square zero. The same statements hold projectively.
For the induced section on the parameter space this bound is exact.
\end{corollary}

\begin{proof}
The local ring of the full linear intersection maps onto the local
ring of $k[X]/E_h$ at $X_0$, since $\theta$ is a closed embedding.
The selected principal Pfaffians in the proof of
Theorem~\ref{thm:small} have square zero in the former ring.
Indeed their squares are determinants of size $2q+2$ which vanish
on the ordinary cones before restriction to $W_n$. Their images
generate the entire nilradical $D_h/E_h$ of the latter ring after
localization. Thus the map on nilradicals is surjective, as is the
map on their quotients by the respective maximal ideals.

To compute the target dimension, choose a $t$ by $t$ minor invertible
at $X_0$. After permuting rows and columns write
\[
 X=\begin{pmatrix}U&V\\L&R\end{pmatrix},
 \qquad Z=R-LU^{-1}V
\]
on the open set where the chosen minor $\det U$ is invertible.
When $t=0$ take $Z=X$. These are local coordinates $U,V,L,Z$,
with $Z(X_0)=0$. Elimination reduces $X$ to $I_t\oplus Z$ by
invertible row and column operations, hence locally
\[
 D_h=I_{h+1-t}(Z),\qquad
 E_h=I_{2(h-t)+1}(Z\oplus Z^{\mathsf T}).
\]
For the latter identity apply elimination also to the transpose block.
The minor identities follow by including all unit pivots and expanding
larger complementary minors. The displayed generators of $E_h$ have
order at least $2(h-t)+1>h+1-t$ at $X_0$.
The $(h+1-t)$-minors of $Z$ are linearly independent homogeneous
polynomials of degree $h+1-t$, because their row and column sets
distinguish their monomials. Their classes thus remain independent
modulo $E_h$ and the product of the local maximal ideal with $D_h$.
Indeed a denominator nonzero at $X_0$ preserves the lowest order.
Counting these minors proves the formula. An independent subset can
be selected from the original Pfaffian images since they span the
target quotient.

The parameter family lies in the chart with first entry of $A$ equal
to one. Dehomogenize the Pfaffians in this chart and repeat the same
local argument for the projective intersections.
\end{proof}

\begin{corollary}[Nonreduced intersections]\label{cor:small-range}
In every characteristic, both scheme-theoretic intersections
$B_q\cap W_n$ and $C_q\cap W_n$ are nonreduced, also projectively,
whenever
\[
 5\le q\le\left\lfloor\frac{3n-2}{2}\right\rfloor .
\]
For $q=5$ over $\mathbb C$ their reductions both equal $S_5$.
\end{corollary}

\begin{proof}
Take $m=\min(n,q-1)$ and $h=q-m$. If $m=q-1$, then $h=1$ and
$m\ge4$. Otherwise $m=n$ and the upper bound on $q$ gives
$m\ge 2h+2$. Thus one may take $a=b=h+1$ and $e=m-2h-2$
and apply Corollary~\ref{cor:small-generators} at $X_0=0$.
The two matrix flattenings have rank $m$ by the first slice and
the fixed support. If $e>0$ the three diagonal coefficient vectors
are independent, giving a concise point in the subformat of side $m$.
The same count with $a=b=\ell$ gives at least
$\binom{\ell}{h+1}^2$ generators for any $h+1\le\ell\le\lfloor m/2\rfloor$.

In the complex fifth case the intrinsic ideal of $S_5$ is generated by
six-rowed matrix flattening minors and principal Pfaffians of size
twelve by \cite[Theorem~1.1]{CEO}. On an ordinary length-five Segre
span each matrix-factor flattening has rank at most five, since it
factors through the coordinate algebra of the finite scheme.
The same rank bound persists under closure. The Pfaffians vanish
set-theoretically on both intersections by
Lemma~\ref{lem:exterior}. Since $S_5$ lies in both intersections,
this proves the assertion for the reductions. It also gives $Z_5=S_5$
over $\mathbb C$.
\end{proof}

\begin{example}[Three symmetric matrices of side four]\label{ex:small-four}
Take $n=m=4$, $a=b=2$ and $h=1$. Then $A=I_4$,
$C=\operatorname{diag}(0,0,1,1)$ and
\[
 B=\begin{pmatrix}
 1&0&x_{11}&x_{21}\\
 0&1&x_{12}&x_{22}\\
 x_{11}&x_{12}&0&0\\
 x_{21}&x_{22}&0&0
 \end{pmatrix}.
\]
The intrinsic fifth ideal on this affine space is $(\det X)$,
while both ordinary fifth ideals induce $(\det X)I_1(X)$.
The class of $\det X$ spans the resulting one-dimensional nilradical
over $k$, with annihilator the ideal of the origin.
On the line $X=xI_2$, the ordinary ideals give $(x^3)$ and the
intrinsic ideals give $(x^2)$. The four geometric border ranks
are all four at $x=0$ and all six away from zero. Over $\mathbb C$
this example displays the embedded structure of
Theorem~\ref{thm:exact} on a particular linear family.
\end{example}

\section{Path matrices at successive thresholds}\label{sec:path}

The family in Section~\ref{sec:small} uses a matrix of free variables. We next prescribe polynomial entries without giving up the affine-linearity of the tensor section. We give two constructions because their exact ranks differ. The first has a simple formula for every threshold before and after symmetric doubling. The second, in Section~\ref{sec:sym-path}, permits simultaneous agreement of all six ranks.

\subsection{The path model}

Over a field $K$ let a finite directed acyclic graph have affine-linear edge labels in $x_1,\ldots,x_N$, with parallel edges allowed. Designate $p\ge1$ starts and $b\ge1$ ends. Repeated designations are permitted. The $(j,i)$ entry of the $b\times p$ matrix $F$ is the sum over paths from start $i$ to end $j$ of the products of the labels, counting the empty path with weight one.

Adjoin a fresh source $s_i$ before each start and a fresh terminal $t_j$ after each end, with a unit edge in each case. Include a private pair of vertices with a single edge labelled $x_i$ for each variable, disjoint from the rest of the graph and from the other pairs. Let $v$ denote the number of vertices after these operations. In a topological order let $N_0$ be the strictly upper triangular matrix of edge labels, adding parallel labels. Then
\[
 (I-N_0)^{-1}=\sum_{i=0}^{v-1} N_0^i,\qquad
 ((I-N_0)^{-1})_{s_i t_j}=F_{ji}.
\]
Indeed matrix multiplication sums exactly the path weights of the indicated length. The fresh source columns and terminal rows of the inverse agree with those of the identity.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=Stealth,thick,
 src/.style={draw=blue!55!black,fill=blue!5,circle,minimum size=7mm,inner sep=1pt},
 snk/.style={draw=teal!70!black,fill=teal!8,circle,minimum size=7mm,inner sep=1pt},
 mid/.style={draw=black!60,fill=black!3,circle,minimum size=4mm,inner sep=1pt}]
\foreach \i/\y in {1/0.82,2/-0.82}{
\node[src] (s\i) at (0,\y) {$s_{\i}$};
\node[mid] (a\i) at (1.4,\y) {};
\node[mid] (b\i) at (4.5,\y) {};
\node[snk] (t\i) at (5.9,\y) {$t_{\i}$};
\draw[->] (s\i)--node[above] {$1$} (a\i);
\draw[->] (b\i)--node[above] {$1$} (t\i);
}
\node[mid] (u) at (2.95,0) {};
\draw[->] (a1)--node[below left] {$x$} (u);
\draw[->] (a2)--node[above left] {$y$} (u);
\draw[->] (u)--node[below right] {$z$} (b1);
\draw[->] (u)--node[above right] {$w$} (b2);
\draw[->] (a1)--node[above] {$1$} (b1);
\node[anchor=west] at (6.55,0) {$\displaystyle F=
\begin{pmatrix}1+xz&yz\\xw&yw\end{pmatrix}$};
\end{tikzpicture}
\caption{Two sources and two terminals. The shared vertex contributes
a rank-one matrix of path polynomials. The direct edge contributes the
constant term. Private input edges are omitted.}\label{fig:path}
\end{figure}

We write $T^\sharp$ for the symmetric triple obtained from a triple $T$ by applying
\[
 D\longmapsto D^\sharp=
 \begin{pmatrix}0&D\\D^{\mathsf T}&0\end{pmatrix}
\]
to each slice. The three labels are unchanged.

\begin{theorem}[Ordinary sections and symmetric doubling]\label{thm:path}
There is an affine-linear closed embedding $T=(A(x),B,C)$ in side $r=v+1$ with $A$ upper unitriangular, $B,C$ constant and all values concise. For every $h\ge0$,
\begin{align*}
 T^*I(B_{r+h})=T^*I(C_{r+h})&=I_{2h+1}(F),\\
 (T^\sharp)^*I(B_{2r+h})=(T^\sharp)^*I(C_{2r+h})&=E_h(F),\\
 (T^\sharp)^*I(S_{2r+h})=(T^\sharp)^*I(Z_{2r+h})&=D_h(F).
\end{align*}
At a point over any extension field put $\rho=\rank F$. The exact ordinary rank of $T$ is $r+\rho$, and both its geometric border ranks are $r+\lceil\rho/2\rceil$. The exact ordinary rank of $T^\sharp$ is $2r+2\rho$, and all four of its geometric border ranks are $2r+\rho$.
\end{theorem}

\subsection{Normal form and lower equations}

Add one isolated vertex. Extend $N_0$ by zero there and put
\[
 A=I-N_0,\qquad
 B=\sum_i e_{s_i}e_{s_i}^{\mathsf T},\qquad
 C=\sum_j e_{t_j}e_{t_j}^{\mathsf T}.
\]
The private entries give an affine-linear inverse on the image. The three diagonal coefficient vectors at the sources, terminals and extra vertex are independent. Invertibility of $A$ gives the two other flattening ranks. The same conciseness holds after doubling, by reading the upper right blocks and using the invertible doubled first slice.

Let $L=A^{-1}$. The matrix $BLC-CLB$ has the block $F^{\mathsf T}$ in source rows and terminal columns, with zeros elsewhere. Its negative is the Schur complement of Lemma~\ref{lem:exterior}. If this negative is denoted by $H$, then for the doubled triple the complement is
\[
 \begin{pmatrix}0&H\\-H^{\mathsf T}&0\end{pmatrix}.
\]
Its minor ideals are those of $F\oplus F^{\mathsf T}$ after removing zero rows and columns and adjusting signs. Its principal Pfaffians of order $2h+2$ are the signed $(h+1)$-minors of $F$ or zero. This proves all the inclusions from right to left in Theorem~\ref{thm:path} and gives exterior ranks $2r+\rho$ and $4r+2\rho$, respectively.

Left multiplication by $L$ gives $(I,B,LC)$. In a new basis replace each terminal vector $e_{t_j}$ by $Le_{t_j}$ and retain the other standard vectors. This change is unitriangular before a fixed reordering, and its inverse is polynomial. In source, terminal and remaining blocks, the resulting triple is
\[
 U(X)=(I,P_X,Q),\qquad
 P_X=\begin{pmatrix}I_p&X&0\\0&0&0\\0&0&0\end{pmatrix},\quad
 Q=\operatorname{diag}(0,I_b,0),\qquad X=F^{\mathsf T}.
\]
Indeed $LC$ fixes every changed terminal vector and kills the remaining standard vectors, while $B$ reads their source entries. Each operation $D\mapsto VDW$ on slices acts on the doubling by congruence with $\operatorname{diag}(V,W^{\mathsf T})$.

These parameter-dependent changes preserve the generated pullback ideals. Over $k$ substitute a variable invertible group action into an equation of an invariant cone. As a polynomial in the change matrices its coefficients vanish on the cone by density of invertible changes. Substitution of the given changes yields one inclusion and use of their polynomial inverses yields the other.

\subsection{Ordinary rank and the two orientations}

Conjugating by block diagonal matrices realizes independent row and column operations on $X$. On reducing $X$ to $\rho$ unit pivots, a single pivot contributes
\[
 \alpha xu+\beta yv+\gamma xv,\quad
 \alpha=(1,1,0),\quad\beta=(1,0,1),\quad\gamma=(0,1,0)
\]
with private row vectors $x,y$ and column vectors $u,v$. Unused coordinates contribute diagonal terms. The three coefficient vectors are independent over any field.

Consider also the triple whose slices are block diagonal with blocks $U(X)$ and $U(Y)^{\mathsf T}$ for an independent matrix $Y$ of the same shape as $X$. The two blocks have a common coefficient space. A transposed pivot can be written in the displayed form with $\alpha$ and $\beta$ interchanged, by relabelling its two rows and columns. For either construction, let $m$ be the total side and $d$ the total number of pivots.

The ordinary rank is $m+d$. The expansion gives the upper bound. To see the lower bound, in an arbitrary simple decomposition select $d$ row vectors whose projections to the span of the pivot vectors $y_i$ form a basis, projecting along all other coordinates. Such vectors exist by the first slice. Quotient the row factor by their span, removing at least $d$ terms. The other coordinate vectors project to a basis of the quotient. In the column flattening the inactive columns are independent on their separate remaining row coordinates. After further projection away from those coordinates the pivot columns at $u_i,v_i$ have the form
\[
 \alpha_i\otimes\bar x_i,\qquad
 \beta_i\otimes\bar y_i+\gamma\otimes\bar x_i ,
\]
where $(\alpha_i,\beta_i)$ is either ordering of $(\alpha,\beta)$. Taking the $\gamma$ component kills the first type and forces all coefficients on the second type in any relation to be zero. The first type is independent. Thus the quotient flattening has rank $m$, proving the lower bound. Interchanging the two column blocks at $Y=X$ gives the doubling, as required.

For geometric border rank, pair opposite orientations first. An opposite pair becomes the symmetric doubling of one pivot after a column permutation. Writing $[x,y]=x\otimes y+y\otimes x$ and $x^2=x\otimes x$, this pair has form
\[
 \alpha[x,y]+\beta[z,w]+\gamma[x,w].
\]
Apply
\[
 ((u+tv)^2-u^2)/t=[u,v]+tv^2
\]
to the ordered pairs $(x,y),(w,z),(x,w)$. The two occurrences of $x^2$ combine into one summand with a single coefficient vector. Five squares suffice in the limit. Pair the remaining pivots of like orientation by Lemma~\ref{lem:pivots}. A lone pivot costs three terms. With one common degeneration parameter the resulting ordinary border bound is $m+\lceil d/2\rceil$. For a doubling use the same reduction and its transpose, so every pivot is matched to its own transpose by congruence. Each unused doubled coordinate is one bracket, which needs just two squares in the limit. This gives partially symmetric border rank at most $2r+\rho$, including in characteristic two. Together with the exterior ranks this proves all the geometric rank assertions.

\subsection{From ranks to inverse-image ideals}

For a generic $p\times b$ matrix $X$, every ordinary border equation at threshold $r+h$ evaluated on $U(X)$ vanishes for $\rank X\le 2h$. It belongs to $I_{2h+1}(X)$ by the generic minor theorem. Likewise every intrinsic border equation on $U(X)^\sharp$ at threshold $2r+h$ gives an element of $I_{h+1}(X)$. For an ordinary equation on the doubling, first substitute the two independent blocks $U(X),U(Y)^{\mathsf T}$ with a column interchange. The result vanishes for $\rank X+\rank Y\le2h$. Lemma~\ref{lem:flags} puts it in the sum of products of minor ideals of total index $2h+1$. Now substitute $X=Y=F^{\mathsf T}$. These are the desired upper inclusions. Border cactus ideals are contained in the corresponding border ideals, and the reverse inclusions were proved over $K$ by exterior equations. This completes the proof of Theorem~\ref{thm:path}.

\section{Symmetric path sections and exact ranks}\label{sec:sym-path}

We give a symmetric realization in which only the first slice varies.
With a single source it also preserves the exact ranks over the ground
field. For several sources the discrepancy between exact and border rank
is controlled by the radical of a bilinear form on the kernel of the
path matrix.

\begin{theorem}\label{thm:sym}
Let $F$ be a $b$ by $p$ path matrix over a field $K$, with $b,p\ge1$.
Let $v$ count the vertices after adjoining the fresh sources, terminals
and private input edges. There is an affine-linear closed embedding
$\Psi(x)=(A(x),B,C)$ into $W_r$ with
\[
 r=2v+p+2,\qquad \det A=(-1)^v,\qquad
 \rank B=p,\qquad \rank C=2b+1 .
\]
The triples are concise. For every $h\ge0$ the same section satisfies
\begin{align}
 \Psi^*I(B_{r+h})=\Psi^*I(C_{r+h})&= E_h(F),
 \label{eq:sym-ordinary}\\
 \Psi^*I(S_{r+h})=\Psi^*I(Z_{r+h})&= D_h(F).
 \label{eq:sym-intrinsic}
\end{align}
The right sides are extended to the algebraic closure for geometric
equations, and the equalities also hold for equations over $K$.

At a point over any extension field, write
\[
 d=\rank F,\qquad \delta=d-\rank(FF^{\mathsf T}).
\]
All four geometric border ranks are $r+d$. Ordinary rank over the
field of the point is $r+d+\delta$. Partially symmetric rank over that
field is also $r+d+\delta$ in characteristic different from two. In
characteristic two it lies between $r+d+\delta$ and $r+d+\delta+1$.

If $p=1$, the two exact ranks and the four geometric border ranks all
equal $r+\mathbf 1_{\{F\ne0\}}$ in every characteristic. The zero and
nonzero cases each lie in a single orbit under simultaneous congruence
whenever nonempty.
\end{theorem}

\subsection{A polynomial congruence}

Write $s_i,t_j$ for the new sources and terminals. Let $N$ be the
strictly upper triangular weighted adjacency matrix in a topological
order, with parallel labels added. Set $G=I-N$ and $L=G^{-1}$.
Use two copies of the vertex basis, denoted by $e_u,d_u$ for each
vertex $u$, and append vectors $a_1,\ldots,a_p,c,z$. In these coordinates
put
\begin{align*}
 A&=\begin{pmatrix}0&G\\G^{\mathsf T}&0\end{pmatrix}\oplus I_{p+2},
\displaystyle\quad B=\sum_{i=1}^p(a_i+d_{s_i})(a_i+d_{s_i})^{\mathsf T},\\
 C&=cc^{\mathsf T}+
 \sum_{j=1}^b(e_{t_j}d_{t_j}^{\mathsf T}+d_{t_j}e_{t_j}^{\mathsf T}).
\end{align*}
The private edges recover the input variables and interchanging the
first two blocks of columns gives the stated determinant. The ranks
of $B,C$ follow from their disjoint blocks within each matrix. The
diagonal coefficient vectors at $z,a_1,c$ are independent, and $A$
is invertible. Hence all three flattenings have full rank.

Apply the congruence $D\mapsto RDR^{\mathsf T}$ with
$R=\operatorname{diag}(I_v,L^{\mathsf T},I_{p+2})$. This sends $A$ to
the matrix $H$ obtained by replacing $G$ by $I_v$. The terminal rows of
$L$ are the corresponding rows of the identity, so $C$ is unchanged.
The expansion $L=\sum_{\ell=0}^{v-1}N^\ell$ shows that
\[
 Rd_{s_i}=d_{s_i}+w_i+\sum_{j=1}^b F_{ji}d_{t_j},
\]
where $w_i$ uses only $d_u$ with $u$ neither a new source nor a new
terminal. Apply the shear $d_{s_i}\mapsto d_{s_i}-w_i$ fixing all other
$d_u$, with its inverse transpose on the $e_u$ and the identity on
the appended coordinates. This preserves $H,C$. All changes and their
inverses are polynomial.

Let $U$ have columns $a_i+d_{s_i}$ and let $W$ have columns $d_{t_j}$.
The resulting normal form is
\begin{equation}\label{eq:path-sym-normal}
 (H,B_{F,F},C),\qquad
 B_{X,Y}=(U+WX)(U+WY)^{\mathsf T}.
\end{equation}
Here $X,Y$ may be independent $b$ by $p$ matrices when considering
ordinary tensors. For the pairing with Gram matrix $H=H^{-1}$,
the columns of $U$ are orthonormal. We use norm to mean the pairing of a vector with itself. The terminal pairs together with
$c$ span a nondegenerate space $V$ orthogonal to the columns of $U$.
The columns of $W$ are totally isotropic in $V$, and $CH$ is orthogonal
projection onto $V$. The orthogonal complement of
$V+\operatorname{im}U$ contains the unit vector $z$.

The polynomial congruences preserve the substituted ideals. Indeed
over the algebraic closure, substitute a variable invertible congruence
into an equation of any of the invariant cones. Each coefficient in the
change-of-basis entries vanishes on the cone by density of the invertible
matrices. Evaluating the change at its parameter-dependent value gives
one inclusion, and the inverse gives the other.

\subsection{The two systems of equations}

The Schur complement in Lemma~\ref{lem:exterior} for
$(H,B_{X,Y},C)$ is
\[
 CHB_{X,Y}-B_{X,Y}HC=WXU^{\mathsf T}-UY^{\mathsf T}W^{\mathsf T}.
\]
Extend the columns of $U,W$ to a basis and use congruence by the
inverse basis matrix. Only the two off-diagonal blocks $X,-Y^{\mathsf T}$
remain. Thus the exterior minors of order $2r+2h+1$ generate
$\sum_{i+j=2h+1} I_i(X)I_j(Y)$ on this family. Indeed the complementary
minors are signed products, and every such product occurs. When
$Y=X$, the principal Pfaffians of order $2r+2h+2$ yield $I_{h+1}(X)$,
since the complementary Pfaffians with $h+1$ indices in each group are
the corresponding minors up to sign. These give the inclusions from
right to left in \eqref{eq:sym-ordinary} and \eqref{eq:sym-intrinsic}
after $X=Y=F$. All the exterior equations are over $K$ and the
congruences preserve the minor and Pfaffian ideals over the polynomial
ring. Moreover the exterior matrix has rank $2r+2d$ at each point of
the section. Consequently every geometric border rank in the theorem
is at least $r+d$.

\subsection{The two-arrow decomposition}

We first compute ordinary rank for \eqref{eq:path-sym-normal} with
the two matrices independent, over any field. Write
\[
 i=\rank X,\qquad j=\rank Y,\qquad t=\rank(XY^{\mathsf T}).
\]
Multiplication on the right by $H$ gives $(I,P,Q)$, where $P=B_{X,Y}H$
and $Q=CH$. In the spaces with respective bases the columns of $U$,
the columns of $W$, their terminal partners $e_{t_j}$, and a basis
of the remaining orthogonal complement, we have
\begin{equation}\label{eq:path-chain}
 P(u,w,y,l)=(u+Y^{\mathsf T}y,\ X(u+Y^{\mathsf T}y),\ 0,\ 0).
\end{equation}
The complement can be split as the line of $c$ and the orthogonal
complement of $V+\operatorname{im}U$. Thus $Q$ is diagonal, with value
one on both terminal spaces and on $c$, and zero elsewhere.

Consider the maps
\[
 K^b \xrightarrow{\ Y^{\mathsf T}\ } K^p \xrightarrow{\ X\ } K^b
\]
from the terminal partners through the $U$ space to the $W$ space,
using the field of the point in place of $K$ if needed. There are
$t$ chains of length two, $i-t$ single arrows from the middle space,
$j-t$ single arrows into it, and isolated vertices. To obtain these
bases, start with a basis of $\operatorname{im}Y^{\mathsf T}\cap\ker X$,
extend it separately in the two subspaces and complete their combined
basis in the middle space. Lift the image basis through $Y^{\mathsf T}$
and append a kernel basis at the starting end. At the other end extend
the images of the middle basis vectors outside $\ker X$. The associated
conjugation preserves $Q$. Formula~\eqref{eq:path-chain} shows that
a length-two chain includes the composite entry of $P$ as well as the
two arrows.

Each of the $i+j-t$ nontrivial chains costs at most one term beyond
its number of vertices, since $I,Q$ are diagonal and $P$ has rank one
on that chain. Isolated coordinates each cost one. In fact ordinary
rank is exactly
\begin{equation}\label{eq:path-mixed-rank}
 r+i+j-t .
\end{equation}
For the lower bound we use substitution in the row factor, as in
layer reduction~\cite[Appendix~B]{AFT}. In any simple decomposition,
choose $i+j-t$ row vectors projecting to a basis on the initial
vertices of the nontrivial chains along all other coordinates. They
exist by the invertible first slice. Quotient the row factor by these
vectors, killing at least $i+j-t$ terms. The images of all noninitial
coordinates, including the isolated ones, form a basis in the quotient.

Flatten on the column factor. To check independence, first project
the row quotient further away from the isolated coordinates. On a chain
the diagonal coefficient vectors are
$\alpha=(1,1,0)$ at a middle-space vertex and $\beta=(1,0,1)$ at a
terminal-space vertex. All arrow coefficients are $\gamma=(0,1,0)$.
These three vectors are independent in every characteristic. For a
single arrow $s\to w$, the $\gamma$ component of the initial column
is $\bar w$, and the final column has none. For a chain
$s\to u\to w$, the $\gamma$ components of the three columns are
$\bar u+\bar w,\bar w,0$ in that order. Bars denote the projected
row vectors. The possible substitutions for the initial row affect
only diagonal coefficients of type $\alpha$ or $\beta$. Hence every
nonfinal active column has coefficient zero in any relation, by the
independence of the displayed nonzero $\gamma$ components. The final
columns are independent on their own row coordinates. Before the
further projection, the isolated columns are likewise independent on
their own surviving coordinates. Thus the flattening after quotient
has rank $r$, proving \eqref{eq:path-mixed-rank}.

Setting $X=Y=F$ gives the ordinary rank formula in the theorem.
To obtain the ordinary border ideal, work instead over the algebraic
closure at generic independent matrices of ranks $i,j$. Here
$t=\min(i,j)$ by openness and the example of aligned coordinate
matrices. All single arrows therefore have the same orientation.
Each pair of them costs at most five terms in border rank by
Lemma~\ref{lem:pivots}, with the coefficient vectors
$\alpha,\beta,\gamma$ above, using transposition if required. Keeping
the ordinary upper bounds for all other blocks gives border rank at
most
\[
 r+\min(i,j)+\left\lceil |i-j|/2\right\rceil
 =r+\left\lceil(i+j)/2\right\rceil .
\]
Consequently every ordinary border equation at threshold $r+h$
vanishes after substitution on a dense open part of each product
of determinantal varieties with $i+j\le 2h$, hence on each product.
By Lemma~\ref{lem:flags} the substituted equation lies in
$\sum_{a+b'=2h+1}I_a(X)I_{b'}(Y)$. Specializing $X=Y=F$ gives the
reverse inclusion for $B_{r+h}$, and thus also for $C_{r+h}$.

\subsection{Partially symmetric decompositions}

For a matrix $X$ over the field in question use the standard dot
product on the source space and set $J=\ker X$. Choose any complement
$R$ of the radical $J\cap J^\perp$ inside $J$. Then $R$ is nondegenerate.
Moreover $J^\perp=\operatorname{im}X^{\mathsf T}$ and the map $X$ on
this image has rank $\rank(XX^{\mathsf T})$. Thus
\[
 \dim(J\cap J^\perp)=\rank X-\rank(XX^{\mathsf T}),\qquad
 \dim R^\perp=2\rank X-\rank(XX^{\mathsf T}).
\]
The map $u\mapsto(U+WX)u$ preserves the pairing, and on $R$ it is
simply $u\mapsto Uu$.

Suppose first that $R,R^\perp$ both admit orthogonal bases. The sum of
the basis squares divided by their respective norms over the two
bases is $I_p$, by inversion of the Gram matrix. Use this decomposition
of $I_p$ in $B_{X,X}=(U+WX)I_p(U+WX)^{\mathsf T}$. The part from
$R^\perp$ costs at most $\dim R^\perp$ squares. The part from $R$,
multiplied on the right by $H$, is orthogonal projection onto $UR$.
The corresponding projector for $C$ is onto $V$.

The three mutually orthogonal spaces
\[
 UR,\qquad V,\qquad (UR+V)^\perp
\]
admit orthogonal bases for the $H$ pairing. Indeed the first does by
assumption, and the last two are nondegenerate and contain the respective
unit vectors $c,z$, so Lemma~\ref{lem:orthogonal} applies. Summing basis
squares divided by norms gives $H^{-1}=H$. The first and second partial
sums give the two projector slices before right multiplication by $H$.
Thus the same $r$ squares represent the three slices after omitting the
part from $R^\perp$. Restoring it gives the upper bound
$r+\dim R^\perp$. For $X=F$ this matches \eqref{eq:path-mixed-rank}
and proves the partially symmetric formula in characteristic different
from two.

In characteristic two at most one of $R,R^\perp$ can have an alternating
restriction of positive dimension, since their orthogonal sum carries the
nonalternating dot product. For a nondegenerate alternating restriction
of dimension $2s>0$, the inverse Gram matrix is itself a nondegenerate
alternating matrix. This follows by taking a symplectic basis, obtained
by successively splitting off hyperbolic pairs. Such a matrix is
congruent to $I_{2s}+\mathbf{1}\mathbf{1}^{\mathsf T}$, where
$\mathbf{1}$ is the column of all ones. Indeed the latter is alternating
and its square is the identity, and all nondegenerate alternating
matrices of the same size have the same symplectic normal form.
It is therefore a sum of $2s+1$ squares. If the exceptional restriction
is on $R^\perp$, apply this to its contribution to $B_{X,X}$.
If it is on $R$, use these squares in the basis of $UR$ for both its
contribution to $H$ and its contribution to $B_{X,X}$. More explicitly,
for a basis matrix $T$ of $UR$ both contributions are
$T(T^{\mathsf T}HT)^{-1}T^{\mathsf T}$, since multiplying on the right
by $H$ gives the orthogonal projector. In either case the cost increases
by at most one.

To finish \eqref{eq:sym-intrinsic}, take $X$ of general rank
$d'=\min(h,p,b)$ over the algebraic closure. Its kernel and the
orthogonal complement of its kernel are nondegenerate and, if nonzero,
nonalternating. These are open conditions on the constant-rank locus
by taking local frames, and hold for a coordinate kernel. Thus they
hold on a dense open subset by irreducibility of the determinantal
variety. We may take $R=\ker X$ there, and the first decomposition
costs $r+d'$ squares. By the prime ideal theorem for generic minors
\cite{BV}, every intrinsic border equation at threshold $r+h$
therefore pulls back to a member of $I_{h+1}(X)$.
Specialize $X=F$. This gives the reverse inclusion for $S_{r+h}$
and hence for $Z_{r+h}$. Both sets of upper ideal inclusions descend
to equations over $K$ by faithful flatness. Taking $h=d$ gives the
common upper bound on the four geometric border ranks at the point.
Together with the exterior lower bound it yields equality.

Finally, for $p=1$ the kernel is either zero or the entire
one-dimensional dot product space. Hence $\delta=0$ and all the
required orthogonal bases exist in every characteristic. For a nonzero
column $F$ a change of basis on the columns of $W$ can send it to the
first coordinate vector. Accompany this by the inverse transpose on the
terminal partners, fixing the other coordinates. The congruence preserves
$H,C,U$ in the sense that it fixes both forms and every column of $U$.
It takes \eqref{eq:path-sym-normal} to the same model for every nonzero
column. The zero column already gives one fixed model. This completes
the proof of Theorem~\ref{thm:sym}.

\begin{corollary}\label{cor:one-source-sym}
Every affine scheme of finite type over a field is an affine-linear
section of all four reduced cones at the same threshold in symmetric
matrix slices. The family can be chosen with two constant slices, one
of rank one, and with all six ranks agreeing at every parameter over
every extension field.
\end{corollary}
\begin{proof}
Use one common source and a separate terminal for each defining polynomial, adding a zero
polynomial if needed. For each monomial use a separate path, absorbing
its coefficient into the first label. A constant uses a single edge.
These paths can be chosen internally disjoint. At $h=0$ both ideals
in Theorem~\ref{thm:sym} are the given ideal, and the one-source rank
assertions apply.
\end{proof}

\begin{example}[An isotropic output row]
Over a field with $\iota^2=-1$ consider the single row $F=(1,\iota)$
with two sources. It has $d=\delta=1$ and its kernel is an isotropic
line. Here $R=0$ and $R^\perp$ is the entire two-dimensional dot product
space, so the first decomposition works even in characteristic two,
where $\iota=1$. Both exact ranks are $r+2$ and all four border ranks
are $r+1$. Replacing the second entry by zero, with the same underlying
graph, gives $d=1$ and $\delta=0$. Both exact ranks drop to $r+1$
while all four border ranks stay fixed.
\end{example}

\section{A prescribed sequence of infinitesimal neighborhoods}\label{sec:powers}

The determinantal formulas give a comparison of entire sequences of closed subschemes in a single affine space. We state it for formal ideals over any field.

\begin{theorem}[Powers on one symmetric section]\label{thm:powers}
Let $J=(f_1,\ldots,f_b)\subseteq K[x_1,\ldots,x_N]$ and $l\ge1$. There is an affine-linear closed embedding $\Phi$ into symmetric triples of some side $m$, with two constant slices, such that simultaneously for $0\le h<l$
\begin{align}
 \Phi^*I(B_{m+h})=\Phi^*I(C_{m+h})&=J^{2h+1},\label{eq:ordinary-power}\\
 \Phi^*I(S_{m+h})=\Phi^*I(Z_{m+h})&=J^{h+1}.\label{eq:intrinsic-power}
\end{align}
At every point over any extension field, the two exact ranks and the four geometric border ranks all coincide. Their common value is $m$ on the zero set and $m+l$ elsewhere. If the generators have a common-source branching program of size $s$, counting the variables, vertices, edge descriptions and outputs, then $m=O(l(s+1))$.
\end{theorem}

\begin{proof}
Adjoin an identically zero generator if the list is empty. Form a path matrix with $l$ sources and $lb$ outputs by taking $l$ disjoint copies of a common-source program, with the same parameter variables in every copy. The resulting matrix $F$ has $l$ diagonal column blocks $f=(f_1,\ldots,f_b)^{\mathsf T}$. Every list of generators can be represented by such a program before copying, by using disjoint paths for the individual monomials. In particular
\[
 I_j(F)=J^j\quad(0\le j\le l),\qquad I_j(F)=0\quad(j>l).
\]
Every product of $j$ generators, with repetition allowed, occurs as a minor using distinct copies, and every minor is a sum of such products up to sign. For $h<l$, the two indices $h,h+1$ are at most $l$. Thus the term with these indices already gives $J^{2h+1}$ in $E_h(F)$ and all other terms lie in this ideal. Also $D_h(F)=J^{h+1}$. Apply Theorem~\ref{thm:sym} with $p=l$. The size claim follows by counting the copied vertices, the new sources and terminals, and the private pairs for the input variables.

At every point $F$ has either zero rank or full column rank. In either case $\ker F$ and its orthogonal complement are the zero space and the full dot product space in one order. Both have orthogonal bases over the field of the point. The decomposition in Theorem~\ref{thm:sym} therefore gives exact partially symmetric rank at most $m+\rank F$ even in characteristic two. The exterior lower bound gives equality for all six ranks.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.76cm,y=.74cm]
\foreach \h in {0,1,2,3}{
 \pgfmathtruncatemacro{\j}{2*\h+1}
 \pgfmathtruncatemacro{\i}{\h+1}
 \node[anchor=east] at (-.3,-1.22*\h) {$h=\h$};
 \foreach \a in {1,...,\j}{
  \fill[blue!64!black] (\a-.94,-1.22*\h+.04) rectangle (\a-.08,-1.22*\h+.38);
 }
 \foreach \a in {1,...,\i}{
  \fill[teal!75!black] (\a-.94,-1.22*\h-.40) rectangle (\a-.08,-1.22*\h-.06);
 }
 \node[anchor=west,font=\small] at (\j,-1.22*\h+.21) {$\j$};
 \node[anchor=west,font=\small] at (\i,-1.22*\h-.23) {$\i$};
}
\fill[blue!64!black] (8.25,-1.1) rectangle (8.95,-.77);
\node[anchor=west] at (9.1,-.94) {ordinary};
\fill[teal!75!black] (8.25,-1.91) rectangle (8.95,-1.58);
\node[anchor=west] at (9.1,-1.75) {intrinsic};
\end{tikzpicture}
\caption{Lengths on one affine line for $J=(x)$ and $l=4$. Each pair of bars refers to the same rank threshold $m+h$. All six ranks are $m$ at the origin and $m+4$ everywhere else.}\label{fig:lengths}
\end{figure}

For a second realization, apply Theorem~\ref{thm:path} to the same block matrix. The doubled triple gives the same powers in its own matrix side $2r$. Off the zero set its ordinary rank is $2r+2l$, while all four border ranks are $2r+l$. Thus these powers alone do not determine the gap between exact and border rank. For even powers in ordinary triples, augment $F$ by one isolated unit pivot in a new row and column. In the undoubled formula,
\[
 I_{2h+1}(1\oplus F)=I_{2h}(F)\quad(h\ge1)
\]
by expansion along the pivot. This yields $J^{2h}$ whenever $2h\le l$.

\paragraph{Coordinates and circuits.}
A division-free circuit with shared multiplications may be used at linear cost if auxiliary coordinates are allowed for the presentation. Introduce one variable $y_i$ for each gate and the equation $y_i-g_i(x,y_1,\ldots,y_{i-1})$ in gate order. A binary addition, subtraction or multiplication gives at most a quadratic equation, represented by a constant number of paths of length at most two. Adjoin the output equations. Elimination expresses each $y_i$ uniquely as the polynomial computed at that gate and gives inverse coordinate ring maps for the original and enlarged zero schemes. Applying Theorem~\ref{thm:powers} in this presentation produces the powers of the \emph{enlarged} ideal. The isomorphism of zero schemes need not identify their neighborhoods in the two ambient affine spaces. For example $(x,y)$ and $(x)$ in their respective affine spaces define the same reduced point but their squares give lengths three and two.

\paragraph{Scope.}
The product formula in side four determines the whole restricted ideal. In higher sides Theorem~\ref{thm:support} gives a subvariety of the support of the nilradical, and the parameter sections determine specific images of that ideal. A remaining problem is to determine the annihilator of the full nilradical in higher sides. A separate question is whether the sharp order $2h+1$ leads to generators of the ordinary ideal near a general point of $B_a$. The order controls the first possible degree of local equations without determining their entire initial ideal.

\end{document}